\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Connected odd dominating sets in complements of powers of cycles}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{problem}[theorem]{Problem}
\numberwithin{equation}{section}

\newcommand{\FF}{\mathbb F}
\newcommand{\cc}[2]{\overline{C_{#1}^{#2}}}
\newcommand{\file}[1]{\texttt{#1}}

\title[Connected odd dominating sets]{Connected odd dominating sets in complements of powers of cycles}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
A connected odd dominating set, or CODS, of a graph is a set of vertices that induces a connected subgraph and
contains an odd number of elements of every closed neighborhood. Caro, Klostermeyer and Yuster asked in 2005 for which
$n$ and $k$ with $n\ge2k+3$ the complement of the $k$-th power of the cycle with $n$ vertices has a CODS. They also
asked whether there is always one if $k$ is $3$ or $4$, and if $n\equiv4\pmod8$. We answer the three questions. There
is no CODS if and only if $n\ge16$ is divisible by $8$, $k$ is $n/2-2$ or $n/2-3$, and $(n,k)\ne(24,9)$. So the
answers to the two special questions are yes. In the proof the odd dominating sets become the solutions of an equation
between polynomials over the field with two elements. The polynomial of the graph is $(x^k+1)(x^{k+1}+1)/(x+1)$, and
there are two cases, depending on whether the factor $x+1$ occurs more often in $x^n+1$ than in this polynomial. In
each case we write down a periodic odd dominating set. It is connected, except perhaps if $n$ is $2k+4$ or $2k+6$. For
the graphs that remain we list all odd dominating sets. There are $4$ or $16$ of them.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{The questions}

Graphs are finite and have no loops and no multiple edges. The \emph{closed neighborhood} $N[v]$ of a vertex $v$
consists of $v$ and of all vertices adjacent to $v$. A set $D$ of vertices is an \emph{odd dominating set} if
$|N[v]\cap D|$ is odd for every vertex $v$. Sutner \cite{Sutner} proved that every graph has an odd dominating set.
Caro, Klostermeyer and Yuster \cite{CKY} asked for more. A \emph{connected odd dominating set}, or \emph{CODS} for
short, is an odd dominating set that induces a connected subgraph. Not every graph has one. For example, the only odd
dominating set of the path with four vertices consists of its two ends.

For $n\ge3$ and $k\ge1$ let $C_n^k$ be the $k$-th power of the cycle with $n$ vertices. Its vertices are the integers
modulo $n$, and two different vertices are adjacent if their distance on the cycle is at most $k$. This paper is about
the complement $\cc nk$ of this graph. The neighbors of a vertex $i$ in $\cc nk$ are
\begin{equation}\label{eq:nb}
  i+k+1,\ i+k+2,\ \dots,\ i+n-k-1.
\end{equation}
This graph is connected if and only if $n\ge2k+3$. A graph that is not connected has no CODS, because an odd
dominating set contains a vertex of every component.

In their last section Caro, Klostermeyer and Yuster state three problems about these graphs. The first one is the
general problem. In the words of the authors it reads as follows.

\begin{problem}[{\cite[page 238]{CKY}}]\label{pb:general}
For which $n$ and $k$, such that $n\ge2k+3$, does $\cc nk$ have a CODS?
\end{problem}

The other two ask for special cases. We state them in our words.

\begin{problem}\label{pb:small}
Does $\cc n3$ have a CODS for every $n\ge9$, and $\cc n4$ for every $n\ge11$?
\end{problem}

\begin{problem}\label{pb:mod}
Does $\cc nk$ have a CODS for all $n$ and $k$ with $n\equiv4\pmod8$ and $n\ge2k+3$?
\end{problem}

\subsection{Two examples}

Part (a) of Figure~\ref{fig:three} shows the graph $\cc82$, in which a vertex $i$ is adjacent to $i+3$, $i+4$ and
$i+5$. The closed neighborhood of a vertex contains three elements of the set $D=\{0,1,4,5\}$ if the vertex belongs to
$D$, and one element of $D$ otherwise. So $D$ is an odd dominating set. It induces a cycle with four vertices, and
therefore it is a CODS.

In the graph $\cc{16}6$ in part (b) a vertex $i$ is adjacent to $i+7$, $i+8$ and $i+9$. For the same reason
$\{0,1,4,5,8,9,12,13\}$ is an odd dominating set, but there is no edge between $\{0,1,8,9\}$ and $\{4,5,12,13\}$. We
shall see that the other odd dominating sets of this graph are translates of this one. So $\cc{16}6$ has no CODS.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95,
  member/.style={circle,draw,fill=black,inner sep=1.2pt},
  other/.style={circle,draw,fill=white,inner sep=1.2pt}]
\begin{scope}
  \foreach \i in {0,...,7}
    \draw[black!35] ({90-45*\i}:1.8) -- ({90-45*(\i+3)}:1.8);
  \foreach \i in {0,...,3}
    \draw[black!35] ({90-45*\i}:1.8) -- ({90-45*(\i+4)}:1.8);
  \foreach \i/\j in {0/4,0/5,1/4,1/5}
    \draw[line width=1.1pt] ({90-45*\i}:1.8) -- ({90-45*\j}:1.8);
  \foreach \i in {0,1,4,5} \node[member] at ({90-45*\i}:1.8) {};
  \foreach \i in {2,3,6,7} \node[other] at ({90-45*\i}:1.8) {};
  \foreach \i in {0,...,7} \node at ({90-45*\i}:2.15) {\scriptsize$\i$};
  \node at (0,-2.8) {(a) $n=8$, $k=2$};
\end{scope}
\begin{scope}[xshift=5.3cm]
  \foreach \i in {0,...,15}
    \draw[black!35] ({90-22.5*\i}:1.8) -- ({90-22.5*(\i+7)}:1.8);
  \foreach \i in {0,...,7}
    \draw[black!35] ({90-22.5*\i}:1.8) -- ({90-22.5*(\i+8)}:1.8);
  \foreach \i/\j in {0/8,0/9,1/8,1/9}
    \draw[line width=1.1pt] ({90-22.5*\i}:1.8) -- ({90-22.5*\j}:1.8);
  \foreach \i/\j in {4/12,4/13,5/12,5/13}
    \draw[line width=1.1pt,dashed] ({90-22.5*\i}:1.8) -- ({90-22.5*\j}:1.8);
  \foreach \i in {0,1,4,5,8,9,12,13} \node[member] at ({90-22.5*\i}:1.8) {};
  \foreach \i in {2,3,6,7,10,11,14,15} \node[other] at ({90-22.5*\i}:1.8) {};
  \foreach \i in {0,...,15} \node at ({90-22.5*\i}:2.15) {\scriptsize$\i$};
  \node at (0,-2.8) {(b) $n=16$, $k=6$};
\end{scope}
\begin{scope}[xshift=10.6cm]
  \foreach \i/\j in {7/19,7/21,9/19,9/21,9/22,9/23,10/21,10/22,10/23,10/0,11/21,11/22,11/23,11/0,12/22,12/23,12/0,
    12/2,14/0,14/2}
    \draw[line width=0.8pt] ({90-15*\i}:1.8) -- ({90-15*\j}:1.8);
  \foreach \i in {0,2,7,9,10,11,12,14,19,21,22,23} \node[member] at ({90-15*\i}:1.8) {};
  \foreach \i in {1,3,4,5,6,8,13,15,16,17,18,20} \node[other] at ({90-15*\i}:1.8) {};
  \foreach \i in {0,...,23} \node at ({90-15*\i}:2.15) {\scriptsize$\i$};
  \node at (0,-2.8) {(c) $n=24$, $k=9$};
\end{scope}
\end{tikzpicture}
\caption{Odd dominating sets (black vertices) in three graphs $\cc nk$. The edges inside the sets are thick. The sets
in (a) and (c) are connected, the set in (b) falls into two pieces. In (c) only the edges inside the set are
drawn.}\label{fig:three}
\end{figure}

\subsection{The answer}

\begin{theorem}\label{thm:main}
Let $k\ge1$ and $n\ge2k+3$. The graph $\cc nk$ has a connected odd dominating set, except in the following two cases,
in which it has none:
\begin{enumerate}
\item[(a)] $n=2k+4$, where $k\equiv2\pmod4$ and $k\ge6$;
\item[(b)] $n=2k+6$, where $k\equiv1\pmod4$, $k\ge5$ and $k\ne9$.
\end{enumerate}
\end{theorem}

In both cases $n$ is divisible by $8$. So we can also say that there is no CODS if and only if $n\ge16$ is divisible
by $8$, $k$ is $n/2-2$ or $n/2-3$, and $(n,k)\ne(24,9)$. The set in Figure~\ref{fig:three}~(c) is a CODS for the pair
$(24,9)$. Table~\ref{tab:small} shows the answer for $n\le40$.

\begin{corollary}
The answers to Problems~\ref{pb:small} and~\ref{pb:mod} are yes.
\end{corollary}

\begin{proof}
In the two exceptional cases $k$ is congruent to $1$ or $2$ modulo $4$, and $n$ is divisible by $8$.
\end{proof}

\begin{table}[ht]
\centering
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}r@{\qquad}cccccccccccccccccc@{}}
\toprule
$n$&\multicolumn{18}{c}{$k$}\\
&1&2&3&4&5&6&7&8&9&10&11&12&13&14&15&16&17&18\\
\midrule
8&b&b\\
12&b&b&a&a\\
16&b&b&b&b&$\bullet$&$\bullet$\\
20&b&b&a&a&b&b&a&a\\
24&b&b&b&b&b&b&a&a&$*$&$\bullet$\\
28&b&b&a&a&b&b&a&a&b&b&a&a\\
32&b&b&b&b&b&b&b&b&b&b&b&b&$\bullet$&$\bullet$\\
36&b&b&a&a&b&b&a&a&b&b&a&a&b&b&a&a\\
40&b&b&b&b&b&b&a&a&b&b&b&b&b&b&a&a&$\bullet$&$\bullet$\\
\bottomrule
\end{tabular}
\medskip
\caption{The graphs $\cc nk$ with $n\le40$ divisible by $4$. A dot means that there is no CODS. The other signs say
which set is a CODS: a stands for Proposition~\ref{prop:first}, b for the set in Proposition~\ref{prop:connected}, and
the star for the set $S_{12}$ in Section~\ref{sec:rest}. If $n$ is not divisible by $4$, there is always a
CODS.}\label{tab:small}
\end{table}

\subsection{What was known}

Let $\kappa$ be the even one of the numbers $k$ and $k+1$. Caro, Klostermeyer and Yuster \cite[Theorems 6 and 7]{CKY}
found a CODS of $\cc nk$, where $n\ge2k+3$, in the following cases: $n$ is not divisible by $4$; $k\le2$; $n$ is
divisible by $2\kappa$; $n=3k$ and $k$ is divisible by $4$; $n/\gcd(n,\kappa)$ is odd and $n>8(\kappa-1)$. They also
found by computer that $\cc{16}5$, $\cc{16}6$ and $\cc{24}{10}$ have no CODS. These are the first three exceptions in
Theorem~\ref{thm:main}.

The odd dominating sets of the graphs $\cc nk$ were studied before by Caro, Klostermeyer and Goldwasser \cite{CKG}.
They showed that the set of all vertices is the only one if and only if $n$ and $k(k+1)$ are relatively prime
\cite[Theorem 1]{CKG}. For powers $n$ of $2$ they proved, with polynomials over the field with two elements, that the
smallest odd dominating sets have $n/2$ elements \cite[Theorem 12]{CKG}. We use such polynomials for all $n$. They also
give the number of odd dominating sets for all $n$ and $k$, see Proposition~\ref{prop:number}.

It is NP-complete to decide whether a graph has a CODS \cite[Theorem 1]{CKY}. Broersma and Li \cite{BL} showed that
this is so even for bipartite graphs, which was another question in the last section of \cite{CKY}.

\subsection{The idea of the proof}

The definition of an odd dominating set is a system of linear equations over the field with two elements. Since the
graph $\cc nk$ looks the same from every vertex, the system can be written as one equation between polynomials modulo
$x^n+1$. The neighborhoods are described by a polynomial with a simple factorization, and there are two cases,
depending on how often the factor $x+1$ occurs in it. In each case we write down a periodic odd dominating set. The
common neighbors of two vertices that are close to each other are consecutive vertices on the other side of the cycle.
If there are at least three of them, then one of them belongs to the set, and in this way the whole set is connected.
In the graphs that remain a vertex has only $3$ or $5$ neighbors, all of them close to the opposite point of the cycle.
There we list all odd dominating sets and look at their components.

\section{Odd dominating sets as polynomials}\label{sec:poly}

From now on let $k\ge1$ and $n\ge2k+3$, and let $G=\cc nk$. We call a set of vertices connected if it induces a
connected subgraph of $G$.

Let $\FF_2$ be the field with two elements. We describe a set $D$ of vertices by the polynomial
$D(x)=\sum_{i\in D}x^i$ in $\FF_2[x]$, where $0\le i<n$, and we calculate modulo $x^n+1$. The sum of two polynomials
belongs to the symmetric difference of the two sets. Multiplication by $x$ moves a set by one step, so it gives a
translate of the set. The value $D(1)$ is $|D|$ modulo $2$. The set of all vertices belongs to
\[
  J(x)=1+x+\cdots+x^{n-1}=\frac{x^n+1}{x+1}.
\]
Let $p(x)$ be the sum of the powers $x^l$ with $0\le l\le2k$ and $l\ne k$. Then
\begin{equation}\label{eq:p}
  p(x)=(1+x+\cdots+x^{k-1})(1+x^{k+1})=\frac{(x^k+1)(x^{k+1}+1)}{x+1}.
\end{equation}

\begin{lemma}\label{lem:char}
A set $D$ is an odd dominating set of $G$ if and only if
\begin{enumerate}
\item[(i)] $|D|$ is odd and $p(x)D(x)\equiv0\pmod{x^n+1}$, or
\item[(ii)] $|D|$ is even and $p(x)D(x)\equiv J(x)\pmod{x^n+1}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The vertices that are different from $i$ and not adjacent to $i$ are the $2k$ vertices $i+j$ with $1\le|j|\le k$. Let
$w_i$ be the number of those that belong to $D$. Then $|N[i]\cap D|=|D|-w_i$. So $D$ is an odd dominating set if and
only if $w_i\equiv|D|+1\pmod2$ for all $i$. Modulo $2$ the number $w_i$ is the coefficient of $x^{i+k}$ in the product
$p(x)D(x)$ modulo $x^n+1$, because $i+k-l$ runs through the $2k$ vertices $i+j$ when $l$ runs through the exponents in
$p(x)$.
\end{proof}

Let $q$ be the largest power of $2$ that divides $n$, and let $M$ be the largest power of $2$ that divides $k(k+1)$.
One of the numbers $k$ and $k+1$ is odd, and the other one is divisible by $M$. In particular $M\ge2$. If $q>M$, then
$2M$ divides $q$, because both numbers are powers of $2$, and so $2M$ divides $n$. If $m$ is odd
and $s$ is a power of $2$, then
\[
  x^{sm}+1=(x^m+1)^s ,
\]
and $x+1$ divides $x^m+1$ only once, because $(x^m+1)/(x+1)=1+x+\cdots+x^{m-1}$ has the value $1$ at $x=1$. So the
factor $x+1$ occurs exactly $q$ times in $x^n+1$. By \eqref{eq:p} it occurs exactly $M+1-1=M$ times in $p(x)$.

\begin{lemma}\label{lem:parity}
If $q\le M$, then every odd dominating set of $G$ has an odd number of elements. If $q>M$, then every odd dominating
set of $G$ has an even number of elements.
\end{lemma}

\begin{proof}
Let $D$ be an odd dominating set. If $|D|$ is odd, then $x^n+1$ divides $p(x)D(x)$, but $x+1$ does not divide $D(x)$.
So $(x+1)^q$ divides $p(x)$, and $q\le M$. If $|D|$ is even, then $p(x)D(x)$ is the sum of $J(x)$ and a multiple of
$x^n+1$. The factor $x+1$ occurs exactly $q-1$ times in $J(x)$, and so it occurs exactly $q-1$ times in $p(x)D(x)$.
Hence $M\le q-1$.
\end{proof}

In every graph the odd dominating sets either all have an odd or all have an even number of elements. This follows
from the main theorem of Batal \cite{Batal}. For the graph $G$ we can also say how many there are.

\begin{proposition}\label{prop:number}
Let $u=\gcd(n,k)$ and $v=\gcd(n,k+1)$. The graph $G$ has exactly $2^{u+v-2}$ odd dominating sets if $q\le M$, and
exactly $2^{u+v-1}$ if $q>M$.
\end{proposition}

\begin{proof}
We show first that the greatest common divisor of $p(x)$ and $x^n+1$ is
\[
  g(x)=\frac{(x^u+1)(x^v+1)}{x+1}.
\]
Since $k$ and $k+1$ are relatively prime, $x^k+1$ and $x^{k+1}+1$ have no common irreducible factor except $x+1$. So an
irreducible factor $f(x)\ne x+1$ of $p(x)$ divides only one of them, say $x^k+1$. Then it occurs in the greatest common
divisor of $p(x)$ and $x^n+1$ as often as in that of $x^k+1$ and $x^n+1$, which is $x^u+1$, and it does not divide
$x^v+1$. The other case is the same. The factor $x+1$ occurs $\min(q,M)$ times in the greatest common divisor. The
largest powers of $2$ that divide $u$ and $v$ are $1$ and $\min(q,M)$ in some order, so $x+1$ occurs $\min(q,M)$ times
in $g(x)$ as well.

The polynomials $E(x)$ with $p(x)E(x)\equiv0\pmod{x^n+1}$ are the multiples of $(x^n+1)/g(x)$. Modulo $x^n+1$ there are
$2^{\deg g}=2^{u+v-1}$ of them. By the theorem of Sutner $G$ has an odd dominating set.

Let $q>M$. By Lemmas~\ref{lem:char} and~\ref{lem:parity} every odd dominating set $D$ satisfies
$p(x)D(x)\equiv J(x)$. Conversely, let $D$ be a set with $p(x)D(x)\equiv J(x)$. Then $x+1$ occurs exactly $q-1$ times in
$p(x)D(x)$, and $q-1-M\ge2M-1-M\ge1$ times in $D(x)$. So $|D|$ is even, and $D$ is an odd dominating set. Hence we get
all odd dominating sets if we add the polynomials $E(x)$ to that of one odd dominating set.

Let $q\le M$. By Lemmas~\ref{lem:char} and~\ref{lem:parity} the odd dominating sets are the sets with an odd number of
elements among those that belong to the polynomials $E(x)$. There is at least one. So exactly half of these sets have an
odd number of elements.
\end{proof}

If $n$ is even, then one of the numbers $u$ and $v$ is even. So there is only one odd dominating set if and only if
$u=v=1$, that is, if $n$ and $k(k+1)$ are relatively prime. This is \cite[Theorem 1]{CKG}.

We use the next lemma to show that sets are connected. We say that $u$ and $u+d$ are consecutive elements of a set $D$
if they belong to $D$, $d\ge1$, and none of the vertices $u+1,\dots,u+d-1$ belongs to $D$. If any two consecutive
elements of $D$ have a common neighbor in $D$, then $D$ is connected.

\begin{lemma}\label{lem:common}
Let $1\le d\le n-2k-2$. Then the $n-2k-1-d$ consecutive vertices
\[
  u+d+k+1,\ u+d+k+2,\ \dots,\ u+n-k-1
\]
are adjacent to $u$ and to $u+d$.
\end{lemma}

\begin{proof}
Such a vertex is $u+j$ with $d+k+1\le j\le n-k-1$, and it is $(u+d)+j'$ with $k+1\le j'\le n-k-1-d$. Now use
\eqref{eq:nb}.
\end{proof}

\section{Two constructions}\label{sec:constructions}

If $n$ is odd, then the set of all vertices is a CODS, because $G$ is connected and every closed neighborhood has
$n-2k$ elements. This is the first case of \cite[Theorem 6]{CKY}. If $n$ is even, then $n\ge2k+4$, and we distinguish
the cases $q\le M$ and $q>M$. The first one is settled by the next proposition with $t=q$.

\begin{proposition}\label{prop:first}
Let $t$ be an even divisor of $n$ such that $n/t$ is odd and $t$ divides $k$ or $k+1$. Then the set $D$ of all vertices
that are not divisible by $t$ is a CODS of $G$.
\end{proposition}

\begin{proof}
The number $|D|=n-n/t$ is odd. The multiples of $t$ form a set with the polynomial $(x^n+1)/(x^t+1)$, so
\[
  D(x)=J(x)+\frac{x^n+1}{x^t+1}.
\]
Modulo $x^n+1$ we have $xJ(x)\equiv J(x)$, and hence $p(x)J(x)\equiv p(1)J(x)=0$, because $p(x)$ has $2k$ terms. Since
$x^t+1$ divides $x^k+1$ or $x^{k+1}+1$, it also divides $p(x)$ by \eqref{eq:p}, because $x+1$ divides the other one of
these two polynomials. So $p(x)D(x)\equiv0$, and $D$ is an odd dominating set by Lemma~\ref{lem:char}.

Now let $u$ and $u+d$ be consecutive elements of $D$. Then $d=1$, or $d=2$ and $u\equiv-1\pmod t$. Two consecutive
vertices are not both divisible by $t$, and thus one of them belongs to $D$. So by Lemma~\ref{lem:common} the two
elements have a common neighbor in $D$ if $n-2k-1-d\ge2$. This is true for $d=1$, and for $d=2$ if $n\ge2k+6$. There
remains the case $d=2$, $n=2k+4$. Then the lemma gives the common neighbor $u+k+3\equiv k+2=n/2\pmod t$. As $n/t$ is
odd, $n/2$ is not divisible by $t$. So this neighbor belongs to $D$. Hence $D$ is connected.
\end{proof}

The sets in Proposition~\ref{prop:first} come from \cite[Theorem 7]{CKY}. There $k$ is odd, $n$ is even,
$t=\gcd(n,k+1)$ and $n/t$ is odd, and it is shown for $n>8k$ that the set is a CODS of $\cc nk$ and of $\cc n{k+1}$.
The authors found it plausible that this is true for all $n\ge2k+5$. Proposition~\ref{prop:first} confirms it, since
$t$ divides $k+1$.

\begin{proposition}\label{prop:second}
Let $q>M$, and let $T\subset\{0,1,\dots,2M-1\}$ contain exactly one of the numbers $c$ and $c+M$ for each
$c=0,1,\dots,M-1$. Then
the set $D$ of all vertices that are congruent to an element of $T$ modulo $2M$ is an odd dominating set of $G$.
\end{proposition}

\begin{proof}
We have $|D|=M\cdot n/(2M)=n/2$, and this is even, because $n$ is divisible by $2M\ge4$. Let $T(x)=\sum_{c\in T}x^c$.
Since $x^c+x^{c+M}=x^c(x+1)^M$ and $1+x+\cdots+x^{M-1}=(x+1)^{M-1}$, we have
\[
  T(x)=(x+1)^{M-1}+(x+1)^MS(x)
\]
for a polynomial $S(x)$. Write $p(x)=(x+1)^Mr(x)$. Then $r(1)=1$, that is, $x+1$ divides $r(x)+1$, and
\[
  p(x)T(x)\equiv(x+1)^{2M-1}r(x)\equiv(x+1)^{2M-1}\pmod{(x+1)^{2M}}.
\]
Here $(x+1)^{2M}=x^{2M}+1$. The polynomial of $D$ is $T(x)(x^n+1)/(x^{2M}+1)$. Hence
\[
  p(x)D(x)=p(x)T(x)\,\frac{x^n+1}{x^{2M}+1}\equiv(x+1)^{2M-1}\,\frac{x^n+1}{(x+1)^{2M}}=J(x)\pmod{x^n+1}.
\]
So $D$ is an odd dominating set by Lemma~\ref{lem:char}.
\end{proof}

For $T=\{0,1,\dots,M-1\}$ the set $D$ consists of blocks of $M$ consecutive vertices. The sets used in
\cite[Theorem 6]{CKY} for $k\le2$ and for $n$ divisible by $2\kappa$ are of this kind, with blocks of length $2$ and
$\kappa$. Another choice of $T$ leaves smaller gaps.

\begin{proposition}\label{prop:connected}
Let $q>M$. If $n\ge2k+7$, then $G$ has a CODS, namely the set $D$ in Proposition~\ref{prop:second} with
\[
  T=\{0,2,\dots,M-2\}\cup\{M+1,M+3,\dots,2M-1\}.
\]
If $n\le2k+6$, then either $k\equiv2\pmod4$ and $n=2k+4$, or $k\equiv1\pmod4$ and $n=2k+6$.
\end{proposition}

\begin{proof}
The set $T$ contains $c$ if $c<M$ is even, and $c+M$ if $c<M$ is odd. So it is one of the sets in
Proposition~\ref{prop:second}. Consecutive elements of $D$ differ by $1$, $2$ or $3$. Therefore any three consecutive
vertices contain an element of $D$. By Lemma~\ref{lem:common} two consecutive elements of $D$ have at least
$n-2k-1-3$ consecutive common neighbors. If $n\ge2k+7$, these are at least three, and one of them belongs to $D$. So
$D$ is connected.

Now let $n\le2k+6$. Since $n$ is even and $n\ge2k+3$, the number $n-2k$ is $4$ or $6$. On the other hand, $n$ is
divisible by $2M$, and $2k$ is congruent to $0$ or $-2$ modulo $2M$. So $n-2k$ is congruent to $0$ or $2$ modulo $2M$.
If $M\ge4$, then this is true modulo $8$, which is impossible. Hence $M=2$, and $k$ is congruent to $1$ or $2$
modulo $4$. If $k\equiv2\pmod4$, then $n-2k\equiv0\pmod4$, and $n=2k+4$. If $k\equiv1\pmod4$, then
$n-2k\equiv2\pmod4$, and $n=2k+6$.
\end{proof}

\section{The graphs that remain}\label{sec:rest}

In this section let $k\equiv2\pmod4$ and $n=2k+4$, or $k\equiv1\pmod4$ and $n=2k+6$. Then $n=8s$ for an integer
$s\ge1$, and $k$ is $4s-2$ in the first and $4s-3$ in the second case. We have $M=2$ and $q\ge8$. Let $h=n/2=4s$. By
\eqref{eq:nb} the neighbors of a vertex $i$ are the vertices
\begin{equation}\label{eq:opposite}
  i+h+j\quad\text{with }|j|\le\rho,\qquad\text{where }\rho=h-k-1=
  \begin{cases}1&\text{if }k=4s-2,\\2&\text{if }k=4s-3.\end{cases}
\end{equation}
Let $S_4$ be the set of all vertices $i$ with $i\equiv0$ or $1\pmod4$. If $s$ is divisible by $3$, let $S_{12}$ be the
set of all vertices that are congruent to one of the numbers $0,2,7,9,10,11$ modulo $12$. This is the set in
Figure~\ref{fig:three}~(c).

\begin{lemma}\label{lem:list}
If $k=4s-3$ and $s$ is divisible by $3$, then $G$ has exactly $16$ odd dominating sets, the four translates of $S_4$
and the twelve translates of $S_{12}$. Otherwise it has exactly four, the translates of $S_4$.
\end{lemma}

\begin{proof}
We have $q>M$. By Proposition~\ref{prop:second} with $T=\{0,1\}$ the set $S_4$ is an odd dominating set, and so are its
four translates. By Proposition~\ref{prop:number} the number of odd dominating sets is $2^{u+v-1}$.

If $k=4s-2$ and $n=2k+4$, then $u=\gcd(k,4)=2$ and $v=\gcd(k+1,2)=1$. This gives four sets. If $k=4s-3$ and $n=2k+6$,
then $v=\gcd(k+1,4)=2$, and $u=\gcd(k,6)=\gcd(k,3)$, because $k$ is odd. If $s$ is not divisible by $3$, then neither is
$k$, and $u=1$. This gives four sets again.

Now let $k=4s-3$, and let $s$ be divisible by $3$. Then $u=3$, and there are $16$ odd dominating sets. The vertices that
are not divisible by $3$ form a set with the polynomial
\[
  E(x)=(x+x^2)\,\frac{x^n+1}{x^3+1}=\frac{x\,(x^n+1)}{x^2+x+1}.
\]
Since $3$ divides $k$, the polynomial $x^2+x+1$ divides $x^k+1$, and by \eqref{eq:p} it divides $p(x)$. So
$p(x)E(x)\equiv0$. Modulo $12$ the set $S_4$ consists of the residues $0,1,4,5,8,9$, and the other set of the residues
$1,2,4,5,7,8,10,11$. Their symmetric difference is $S_{12}$. Hence $p(x)S_{12}(x)\equiv p(x)S_4(x)\equiv J(x)$. Since
$|S_{12}|=n/2$ is even, $S_{12}$ is an odd dominating set. The distances between consecutive elements of $S_{12}$ are
$2,5,2,1,1,1$ in this order, and then they repeat. Since $5$ occurs only once in a period, $S_{12}$ has twelve different
translates, and none of them is a translate of $S_4$. Together these are all $16$ sets.
\end{proof}

\begin{lemma}\label{lem:pieces}
The set $S_4$ is connected if and only if $s=1$. If $k=4s-3$ and $s$ is divisible by $3$, then the set $S_{12}$ is
connected if and only if $s=3$.
\end{lemma}

\begin{proof}
Let $D$ be one of the two sets. We cut $D$ into clusters: consecutive elements of $D$ belong to the same cluster if
their distance is at most $2$. The clusters of $S_4$ are the sets $\{4r,4r+1\}$, and the distance from one to the next
is $3$. The clusters of $S_{12}$ are the sets
\[
  \{12r+7,\ 12r+9,\ 12r+10,\ 12r+11,\ 12r+12,\ 12r+14\},
\]
and the distance from one to the next is $5$. The number $h=4s$ is divisible by the period of $D$, which is $4$ or
$12$. So $C+h$ is a cluster whenever $C$ is one, and $C+h\ne C$, because a cluster is shorter than a period.

Let $i$ be an element of the cluster $C$. By \eqref{eq:opposite} the neighbors of $i$ in $D$ are elements of $D$ whose
distance from $i+h\in C+h$ is at most $2$. So they belong to $C+h$. Hence no edge joins $C\cup(C+h)$ to the other
clusters. If $D$ is connected, it follows that $D$ has only two clusters. The number of clusters is $n/4=2s$ for $S_4$
and $n/12=2s/3$ for $S_{12}$. So $s=1$ or $s=3$, respectively.

Conversely, let $s=1$ and $D=S_4$, or $s=3$ and $D=S_{12}$. Then $D$ consists of two clusters $C$ and $C+h$. The
distance of consecutive elements $u$ and $v$ of a cluster is at most $\rho$. Indeed, it is $1$ for $S_4$, and for
$S_{12}$ it is at most $2$ and $\rho=2$. By \eqref{eq:opposite} the vertex $v+h$ is adjacent to $u$ and to $v$. So every
cluster lies in one component of $D$, and this is the same component for both clusters. Hence $D$ is connected.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If $n$ is odd or $q\le M$, there is a CODS by the beginning of Section~\ref{sec:constructions} and by
Proposition~\ref{prop:first}. Let $q>M$. By Proposition~\ref{prop:connected} there is a CODS, or $G$ is one of the
graphs of this section. By Lemma~\ref{lem:list} the odd dominating sets of $G$ are then the translates of $S_4$, and of
$S_{12}$ if $k=4s-3$ and $3$ divides $s$. A translate of a set is connected if and only if the set itself is. So by
Lemma~\ref{lem:pieces} there is a CODS if and only if $s=1$, or $s=3$ and $k=4s-3$. These are the pairs $(n,k)=(8,2)$,
$(8,1)$ and $(24,9)$. All other graphs of this section have no CODS, and these are the graphs in (a) and (b).
\end{proof}

\section{Programs and open questions}\label{sec:programs}

Two programs in Python accompany this paper. The proof does not use them. The program \file{verify.py} knows only the
definitions. For $n\le20$, and for $n=24$ with $k=9$ and $k=10$, it goes through all sets of vertices. For all
$n\le100$ it solves the system of linear equations and tests the solutions one by one until it finds a connected one,
or until there are no more. The program \file{second\_check.py} shares no code with the first one. It tests the steps
of the proof, lists the odd dominating sets of the graphs in Section~\ref{sec:rest} with polynomials for $n\le240$, and
computes the letters in Table~\ref{tab:small}. Both programs agree with Theorem~\ref{thm:main} in all cases.

Our theorem does not say how small a CODS can be. The smallest size of an odd dominating set of $\cc nk$ is the subject
of \cite[Problem 1]{CKG}, and we do not know a general answer. By the proof of Proposition~\ref{prop:number} it is the
smallest number of nonzero coefficients in a coset of a cyclic code.

The method applies to every circulant graph, that is, to every graph whose vertices are the integers modulo $n$ and in
which the adjacency of two vertices depends only on their difference. The odd dominating sets are again the solutions
of one equation between polynomials. Which circulant graphs have a CODS?

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}